\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Almost everywhere divergence of interpolating polynomials of degree n+o(n) and Erd\H{o}s Problem 1152},
  pdfauthor={Qiyuan Gu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\arctanh}{arctanh}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Ai}{Ai}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\title{Almost everywhere divergence of interpolating polynomials\\
of degree \(n+o(n)\) and Erd\H{o}s Problem 1152}
\author{Qiyuan Gu}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For each \(n\ge1\), let \(X_n\) be a set of \(n\) distinct points of
\([-1,1]\), and let \(r_n\ge0\) be integers with \(r_n=o(n)\).
We prove that there is a continuous function \(f\) on \([-1,1]\) such
that every sequence of polynomials \(p_n\) of degree at most \(n+r_n\)
with \(p_n=f\) on \(X_n\) satisfies
\(\limsup_{n\to\infty}|p_n(x)|=\infty\) for almost every \(x\in[-1,1]\).
This answers Erd\H{o}s Problem 1152 affirmatively, in a stronger form,
and extends the theorem of Erd\H{o}s and V\'ertesi on the almost
everywhere divergence of Lagrange interpolation at arbitrary nodes.
By a theorem of Erd\H{o}s, Kro\'o, and Szabados, the condition
\(r_n=o(n)\) cannot be replaced by \(r_n\le\varepsilon n\) for any
fixed \(\varepsilon>0\).
The proof uses the lower bounds of Olevskii and Ulanovskii for sampling
constants in Bernstein spaces and the asymptotics of Kriecherbauer,
Schubert, Sch\"uler, and Venker for Christoffel--Darboux kernels with
varying weights.
\end{abstract}

\section{Introduction}

Let \(\Pi_d\) denote the space of real polynomials of degree at most
\(d\). For each \(n\ge1\), let \(X_n\subset[-1,1]\) be a set of \(n\)
distinct points, the \(n\)-th row of a triangular array of nodes; no
relation between different rows is assumed. We write \(|E|\) for the
Lebesgue measure of a set \(E\subset\R\) and \(\norm{\cdot}_\infty\) for
the uniform norm on \([-1,1]\).

For a continuous function \(f\) on \([-1,1]\), let
\(L_nf\in\Pi_{n-1}\) be the Lagrange interpolation polynomial of \(f\)
at the points of \(X_n\). Erd\H{o}s and V\'ertesi \cite{EV80,EV81}
proved that for every array \((X_n)\) there is a continuous \(f\) such
that \(\limsup_{n\to\infty}|L_nf(x)|=\infty\) for almost every
\(x\in[-1,1]\).
The situation changes when the interpolating polynomials are allowed to
have a larger degree. Let \(E_m(f)\) denote the error of best uniform
approximation of \(f\) by polynomials in \(\Pi_m\).
Erd\H{o}s, Kro\'o, and Szabados \cite{EKS89} characterized the arrays
\((X_n)\) with the following property: for every continuous \(f\) and
every \(\varepsilon>0\) there are polynomials
\(p_n\in\Pi_{\lfloor(1+\varepsilon)n\rfloor}\) with \(p_n=f\) on \(X_n\)
and
\(\norm{f-p_n}_\infty=O\bigl(E_{\lfloor(1+\varepsilon)n\rfloor}(f)\bigr)\);
in particular, \(\norm{f-p_n}_\infty\to0\). A theorem of this form, with
the conclusion \(\norm{f-p_n}_\infty\to0\), had been stated by Erd\H{o}s
\cite[Theorem~4]{Erdos43}. The Chebyshev nodes have this property.
The following question, in which \(\varepsilon\) is replaced by a
sequence tending to zero, is Problem~2.42 of the collection
\cite{Favorite99} of problems of Erd\H{o}s.

\begin{quote}
Let \(X_n\) be an arbitrary point group, and let \(\varepsilon_n\to0\)
as slowly as we please. Is it true that there always exists a continuous
\(f\) for which if \(p_n\) is a polynomial of degree
\(<n(1+\varepsilon_n)\) which satisfies \(p_n(x_{k,n})=f(x_{k,n})\),
\(k=1,\dots,n\), then \(p_n\) will diverge almost everywhere?
\end{quote}

This is Erd\H{o}s Problem 1152 \cite{Bloom}. We prove that the answer is
yes.

\begin{theorem}\label{thm:main}
For each \(n\ge1\), let \(X_n\subset[-1,1]\) be a set of \(n\) distinct
points, and let \(r_n\ge0\) be integers with \(r_n/n\to0\).
There is a continuous function \(f\colon[-1,1]\to\R\) such that every
sequence of polynomials \(p_n\in\Pi_{n+r_n}\) with
\[
 p_n(x)=f(x)\qquad(x\in X_n,\ n\ge1)
\]
satisfies
\begin{equation}\label{eq:divergence}
 \limsup_{n\to\infty}|p_n(x)|=\infty
 \quad\text{for almost every }x\in[-1,1].
\end{equation}
\end{theorem}

If \(\varepsilon_n\to0\) and \(\deg p_n<(1+\varepsilon_n)n\), then
\(\deg p_n\le n+r_n\) with
\(r_n=\max\{0,\lceil\varepsilon_nn\rceil-1\}=o(n)\). Theorem~\ref{thm:main}
therefore answers the question above, and the conclusion
\eqref{eq:divergence} is stronger than divergence. Since
\(L_nf\in\Pi_{n-1}\), Theorem~\ref{thm:main} contains the theorem of
Erd\H{o}s and V\'ertesi. By the theorem of Erd\H{o}s, Kro\'o, and
Szabados, the hypothesis \(r_n=o(n)\) cannot be replaced by
\(r_n\le\varepsilon n\) with a fixed \(\varepsilon>0\).
For background on the divergence of Lagrange interpolation we refer to
the monograph of Szabados and V\'ertesi \cite{SV90}.

The proof has a local and a global part. Let \(H>1\). The local part,
Sections~\ref{sec:bernstein}--\ref{sec:arbitrary}, shows that after
passing to a subsequence of the rows, almost every point of \((-1,1)\)
lies in arbitrarily short intervals \(I\) with the following property:
for every large \(n\) in the subsequence there are values in \([-1,1]\)
at the points of \(X_n\) such that every polynomial in \(\Pi_{n+r_n}\)
taking these values exceeds \(H\) in absolute value on a subset of \(I\)
of measure at least \(c_H|I|\), where \(c_H>0\) depends only on \(H\)
(Proposition~\ref{prop:local}). Three cases are distinguished, according
to the behaviour of a weak limit \(\nu\) of the normalized counting
measures of the sets \(X_n\) and of its logarithmic potential \(V\).
At points where \(V\) exceeds its infimum over the support of \(\nu\),
the values are those of a single fundamental polynomial of Lagrange
interpolation; this polynomial is exponentially large near the point,
and by Remez's inequality the same is true of its product with any
polynomial of degree \(o(n)\) (Section~\ref{subsec:above}).
At the remaining points we use functions of exponential type less than
\(\pi\) that are bounded by one on a given set of density close to one
and are large at some point; they are provided by the work of Olevskii
and Ulanovskii \cite{OU} (Lemma~\ref{lem:bernstein}). Where \(\nu\) has
density zero, these functions are turned into polynomials by
periodization (Section~\ref{sec:sparse}). Where \(\nu\) has positive
density, the nodes outside a short interval act on that interval, after
rescaling, as the external field
\(Q(u)=\frac12\bigl((1+u)\log(1+u)+(1-u)\log(1-u)\bigr)\), and the
functions of exponential type are turned into polynomials by means of
the Christoffel--Darboux kernels of the weights \(e^{-2sQ_s}\) with
\(Q_s\) close to \(Q\), whose asymptotics, uniform in \(Q_s\), are due
to Kriecherbauer, Schubert, Sch\"uler, and Venker \cite{KSSV}
(Sections~\ref{sec:kernel}, \ref{sec:weighted}, and
\ref{subsec:minimum}). In the last two cases a count of sign changes
(Lemma~\ref{lem:signs}) shows that the freedom of \(r_n\) additional
degrees can make the interpolating polynomial small on only a bounded
proportion of the intervals where the constructed polynomial is large.
In the global part, Section~\ref{sec:finite} combines finitely many rows
in such a way that, for every choice of the interpolating polynomials,
the set where all of them are bounded by \(H\) has measure less than a
prescribed \(\delta\), and Section~\ref{sec:baire} obtains the function
\(f\) from the Baire category theorem.

\section{Functions of exponential type and a sign-change lemma}
\label{sec:bernstein}

For \(\sigma>0\), the Bernstein space \(B_\sigma\) consists of the
entire functions of exponential type at most \(\sigma\) that are bounded
on \(\R\); for such a function \(g\) we write
\(\norm{g}_{\R}=\sup_{\R}|g|\).
The following lemma is a variant of \cite[Lemma~4.1]{OU}.

\begin{lemma}\label{lem:bernstein}
There are absolute constants \(c,c',c_1,C>0\) with the following
property. Let \(\rho\) be a sufficiently large integer, and put
\[
 R_0=\rho-\sqrt{\rho},
 \qquad \gamma=R_0^{-1/9}.
\]
For every finite set \(\Gamma\subset[-\rho,\rho)\) with
\(\#\Gamma\le2\rho+1\), there is an entire function \(g=g_\Gamma\), real
on \(\R\), such that
\begin{align}
 &g\in B_{\pi-4\gamma},
 \qquad \max_{\Gamma}|g|\le1,
 \qquad \norm{g}_{\R}\le C\log\rho, \label{eq:bernstein-norm}\\
 &g(u_0)\ge c\log\rho
 \quad\text{for some }u_0\text{ with }|u_0|\le R_0, \label{eq:bernstein-value}\\
 &|g(u)|\le C(|u|-R_0)^{-3}
 \quad (|u|\ge\rho). \label{eq:bernstein-tail}
\end{align}
Moreover, \(g\ge c'\log\rho>1\) on an interval of length \(c_1\)
contained in \((-\rho,\rho)\setminus\Gamma\), and
\begin{equation}\label{eq:bernstein-integral}
 \norm{g_\Gamma}_{L^1(\R)}\le C_\rho,
 \qquad
 \int_{|u|>T}|g_\Gamma(u)|\,du
 \le\frac{C}{(T-R_0)^2}\quad(T\ge\rho),
\end{equation}
where \(C_\rho\) depends only on \(\rho\).
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~4.1, pp.~184--185]{OU}, in which the
type \(\pi-4R_0^{-1/9}\) is used in place of
\[
 w=\pi-8\gamma .
\]
Put \(\Lambda=\Gamma+2R_0\Z\). Since \(\Gamma\) is finite, \(\Lambda\)
is uniformly discrete, and since \(\Lambda\) is periodic it has a
uniform density \(D\), with
\[
 D\le\frac{2\rho+1}{2R_0}\le1+CR_0^{-1/2}.
\]
For a uniformly discrete set \(\Lambda'\subset\R\) and \(\sigma>0\), let
\[
 K_s(\Lambda',B_\sigma)
 =\sup\Bigl\{\norm{f}_{\R}:f\in B_\sigma,\ \sup_{\Lambda'}|f|\le1\Bigr\}
 \in[1,\infty]
\]
be the sampling constant. We claim that
\begin{equation}\label{eq:sampling-bound}
 K_s(\Lambda,B_w)\ge c\log R_0 .
\end{equation}
This is trivial if \(K_s(\Lambda,B_w)=\infty\). Otherwise \(\Lambda\) is
a sampling set for \(B_w\), and Beurling's theorem
\cite[Theorem~C(i), p.~179]{OU} gives \(D>w/\pi\). The set \(D\Lambda\)
has uniform density one and \(w/D<\pi\), so
\cite[Theorem~1(i), p.~180]{OU} gives
\[
 K_s(\Lambda,B_w)
 =K_s(D\Lambda,B_{w/D})
 \ge C\log\frac{\pi}{\pi-w/D}.
\]
Since \(D>w/\pi\ge1/2\) and \(\pi D-w\le\pi CR_0^{-1/2}+8\gamma\), we
have
\[
 0<\pi-\frac wD=\frac{\pi D-w}{D}\le C\gamma,
\]
and \eqref{eq:sampling-bound} follows.

By \eqref{eq:sampling-bound} and the definition of the sampling
constant, there is \(g_1\in B_w\) with \(\sup_\Lambda|g_1|\le1\) and
\(\norm{g_1}_{\R}\ge\frac c2\log R_0\); multiplying \(g_1\) by a constant
in \((0,1]\), we may assume that
\(\norm{g_1}_{\R}=\frac c2\log R_0\). Choose \(u_0\in\R\) with
\(|g_1(u_0)|\ge\frac12\norm{g_1}_{\R}\). Since \(\Lambda\) is invariant
under translation by \(2R_0\), we may assume that \(|u_0|\le R_0\), and
after multiplying \(g_1\) by a constant of modulus one, that
\(g_1(u_0)>0\). Replacing \(g_1(z)\) by
\((g_1(z)+\overline{g_1(\bar z)})/2\), we may also assume that \(g_1\)
is real on \(\R\); this changes neither the value \(g_1(u_0)\) nor the
type, and does not increase \(|g_1|\) on \(\R\). Put
\[
 g(u)=g_1(u)\left(\frac{\sin(\gamma(u-u_0))}
 {\gamma(u-u_0)}\right)^4.
\]
Then \(g\in B_{w+4\gamma}=B_{\pi-4\gamma}\), \(g(u_0)=g_1(u_0)\), and
\(|g|\le|g_1|\) on \(\R\). This gives \eqref{eq:bernstein-norm} and
\eqref{eq:bernstein-value}. If \(|u|\ge\rho\), then
\(|u-u_0|\ge|u|-R_0\ge\sqrt\rho\), and therefore
\[
 |g(u)|\le\frac{\norm{g_1}_{\R}}{\gamma^4|u-u_0|^4}
 \le\frac{CR_0^{4/9}\log R_0}{\sqrt\rho}\,(|u|-R_0)^{-3}
 \le C(|u|-R_0)^{-3}.
\]
This is \eqref{eq:bernstein-tail}, and \eqref{eq:bernstein-integral}
follows from \eqref{eq:bernstein-norm} and \eqref{eq:bernstein-tail}.
Finally, Bernstein's inequality gives
\(\norm{g'}_{\R}\le\pi\norm{g}_{\R}\le\pi C\log\rho\), so by
\eqref{eq:bernstein-value} there are absolute constants \(c',c_1>0\) such
that \(g\ge c'\log\rho\) on the interval \(|u-u_0|\le c_1/2\). For large
\(\rho\) we have \(c'\log\rho>1\) and \(c_1/2<\sqrt\rho\), so that this
interval lies in \((-\rho,\rho)\) and contains no point of \(\Gamma\).
\end{proof}

For a finite set \(Y\subset\R\), define
\[
 P_Y(x)=\prod_{y\in Y}(x-y).
\]

\begin{lemma}\label{lem:signs}
Let \(Y\subset\R\) be a set of \(N\ge1\) points, let \(H>0\), and let
\(d\ge0\) be an integer. Let \(J_1,\ldots,J_K\) be pairwise disjoint
intervals, numbered from left to right, none of which meets \(Y\), and
let \(B_1,\ldots,B_K\in\Pi_{N-1}\) satisfy
\begin{equation}\label{eq:signs-hypothesis}
 \max_{y\in Y}\sum_{j=1}^K|B_j(y)|\le2,
 \qquad
 B_j(x)>2H+\sum_{i\ne j}|B_i(x)|\quad(x\in J_j,\ 1\le j\le K).
\end{equation}
Then there are values \(v_y\in[-1,1]\), \(y\in Y\), such that every
\(p\in\Pi_{N+d}\) with \(p(y)=v_y\) for all \(y\in Y\) satisfies
\(|p|>H\) on all of \(J_j\) for at least \((K-d-1)/2\) indices \(j\).
\end{lemma}

\begin{proof}
Since \(J_j\) does not meet \(Y\), the polynomial \(P_Y\) has constant
sign on \(J_j\). Choose \(\varepsilon_j\in\{1,-1\}\) such that
\(\varepsilon_j\sgn P_Y=(-1)^j\) on \(J_j\), and put
\(B=\frac12\sum_j\varepsilon_jB_j\). By \eqref{eq:signs-hypothesis},
\(|B|\le1\) on \(Y\), and
\(\varepsilon_jB\ge\frac12\bigl(B_j-\sum_{i\ne j}|B_i|\bigr)>H\) on
\(J_j\), so that
\begin{equation}\label{eq:alternating}
 |B|>H
 \quad\text{and}\quad
 \sgn(B/P_Y)=(-1)^j
 \quad\text{on }J_j.
\end{equation}
Set \(v_y=B(y)\). Let \(p\in\Pi_{N+d}\) with \(p=B\) on \(Y\). Then
\(p=B+P_Yq\) with \(q\in\Pi_d\). Let \(j_1<\dots<j_k\) be the indices
\(j\) for which \(J_j\) contains a point \(x_j\) with \(|p(x_j)|\le H\).
At such a point, \(|B+P_Yq|\le H<|B|\), so that \(q(x_j)\ne0\) and
\(\sgn q(x_j)=-\sgn(B/P_Y)(x_j)=(-1)^{j+1}\) by
\eqref{eq:alternating}. The sequence \(((-1)^{j+1})_{j=1}^K\) has
\(K-1\) sign changes, and deleting one term of a finite sequence of
signs removes at most two sign changes. Hence the numbers
\(q(x_{j_1}),\dots,q(x_{j_k})\) have at least \(K-1-2(K-k)=2k-K-1\)
sign changes. As \(x_{j_1}<\dots<x_{j_k}\), the polynomial \(q\) has at
least \(2k-K-1\) zeros, and since \(q\not\equiv0\) when \(k\ge1\), we
obtain \(2k-K-1\le d\), that is,
\begin{equation}\label{eq:sign-count}
 k\le\frac{K+d+1}{2}.
\end{equation}
For the remaining \(K-k\ge(K-d-1)/2\) indices \(j\) we have \(|p|>H\) on
all of \(J_j\).
\end{proof}

\section{The external field \texorpdfstring{\(Q\)}{Q} and Christoffel--Darboux kernels}
\label{sec:kernel}

For a finite positive Borel measure \(\mu\) on \(\R\) with compact
support, let
\[
 V_\mu(x)=\int\log|x-y|\,d\mu(y)
\]
be its logarithmic potential. Let \(\Sigma\subset\R\) be a compact
interval, \(F\) a real continuous function on \(\Sigma\), and \(\tau>0\).
The equilibrium measure of mass \(\tau\) in the external field \(F\) on
\(\Sigma\) is the positive measure \(\mu\) on \(\Sigma\) of mass
\(\tau\) for which \(F-V_\mu\) is equal to a constant on \(\supp\mu\)
and is at least this constant on \(\Sigma\); these conditions determine
\(\mu\) uniquely \cite[Section~2]{KSSV}. Define
\begin{equation}\label{eq:field}
 Q(u)=\frac12\bigl((1+u)\log(1+u)+(1-u)\log(1-u)\bigr),
 \qquad |u|<1.
\end{equation}
Then \(Q(0)=0\), \(Q'(u)=\arctanh u\), and
\(Q''(u)=(1-u^2)^{-1}\). The function \(Q\) extends holomorphically to
the strip
\[
 \Omega_0=\{z\in\C:|\re z|<1\}.
\]

\begin{lemma}\label{lem:equilibrium}
Let \(0<t<1\) and \(a_t=\sqrt{1-(1-t)^2}\). For every compact interval
\(\Sigma\) with \([-a_t,a_t]\subset\Sigma\subset(-1,1)\), the
equilibrium measure of mass \(t\) in the external field \(Q\) on
\(\Sigma\) has the density
\begin{equation}\label{eq:density}
 \psi_t(u)=\frac1\pi
 \arccos\frac{1-t}{\sqrt{1-u^2}}\,
 \one_{\{|u|<a_t\}}.
\end{equation}
\end{lemma}

\begin{proof}
For \(|u|\ne a_t\),
\begin{equation}\label{eq:density-derivative}
 \partial_t\psi_t(u)=
 \frac{\one_{\{|u|<a_t\}}}{\pi\sqrt{a_t^2-u^2}},
\end{equation}
which is the density of the arcsine distribution \(\omega_t\) on
\([-a_t,a_t]\). Hence \(\psi_t(u)\,du=\int_0^t\omega_s\,ds\) has mass
\(t\). We write \(V_{\psi_t}\) for the logarithmic potential of this
measure. For \(x>0\), the integral \(\int(x-y)^{-1}\,d\omega_s(y)\),
taken as a principal value when \(x<a_s\), equals
\((x^2-a_s^2)^{-1/2}\) if \(x>a_s\) and \(0\) if \(x<a_s\). Integrating
over \(s\), which is justified by Fubini's theorem for the Cauchy
transforms in the upper half-plane followed by passage to the boundary
values, we obtain for \(0<x<a_t\)
\begin{equation}\label{eq:cauchy}
 V_{\psi_t}'(x)
 =\int_0^{1-\sqrt{1-x^2}}\frac{ds}{\sqrt{x^2-a_s^2}}
 =\int_{\sqrt{1-x^2}}^{1}\frac{dv}{\sqrt{v^2-(1-x^2)}}
 =\arctanh x=Q'(x),
\end{equation}
where we substituted \(v=1-s\) and used \(a_s^2=1-(1-s)^2\).
For \(a_t<x<1\), the upper limit of the first integral in
\eqref{eq:cauchy} is replaced by \(t<1-\sqrt{1-x^2}\), and so
\(V_{\psi_t}'(x)<Q'(x)\). Both functions are odd. Therefore
\(Q-V_{\psi_t}\) is constant on \([-a_t,a_t]\) and larger than this
constant elsewhere in \((-1,1)\).
\end{proof}

Throughout the paper,
\[
 A=[-1/4,1/4].
\]
The next lemma collects the consequences of \cite{KSSV} that we use.

\begin{lemma}\label{lem:kernel}
Let \(0<t<1\) with \(a_t>1/4\), and let \(a_t<b<1\). There are compact
intervals \(J_0\subset J_1\subset(-a_t,a_t)\), with \(A\) contained in
the interior of \(J_0\) and \(J_0\) in the interior of \(J_1\), a bounded
open set \(\Omega\) with \([-b,b]\subset\Omega\) and
\(\overline\Omega\subset\Omega_0\), and numbers \(\delta,d_0>0\) with
the following property. Let \(\mathcal U\) be the set of all bounded
holomorphic functions \(F\) on \(\Omega\) that are real on
\(\Omega\cap\R\) and satisfy \(\sup_{\Omega}|F-Q|<\delta\). For each
integer \(s\ge1\), let \(m=\lfloor ts\rfloor\) and \(c_s=s/2\), let
\(Q_s\in\mathcal U\), let \(p_0,\ldots,p_{m-1}\) be the orthonormal
polynomials for the weight \(e^{-2sQ_s(x)}\) on \([-b,b]\), and put
\begin{equation}\label{eq:kernel}
 K_s(x,z)=e^{-sQ_s(x)-sQ_s(z)}
 \sum_{j=0}^{m-1}p_j(x)p_j(z).
\end{equation}
Let \(\beta_{s,y}\) be twice the density at \(y\) of the equilibrium
measure of mass \(m/s\) in the external field \(Q_s\) on \([-b,b]\).
Then, as \(s\to\infty\),
\begin{equation}\label{eq:sine-limit}
 \frac1{c_s}K_s\Bigl(y+\frac u{c_s},y+\frac v{c_s}\Bigr)
 =\frac{\sin\bigl(\pi\beta_{s,y}(u-v)\bigr)}{\pi(u-v)}+o(1)
\end{equation}
uniformly for \(y\in A\), for \(u,v\) in any bounded subset of \(\R\),
and for \(Q_s\in\mathcal U\); for \(u=v\) the quotient is read as
\(\beta_{s,y}\). Moreover, there is a constant \(C\) such that, for all
sufficiently large \(s\) and all \(Q_s\in\mathcal U\),
\begin{align}
 \frac{|K_s(x,z)|}{c_s}
 &\le \frac{C}{1+s|x-z|}
 &&(x,z\in J_1), \label{eq:bulk-kernel}\\
 \frac{|K_s(x,z)|}{c_s}
 &\le Cs^{-5/6}
 &&\bigl(x\in[-b,b]\setminus J_0,\ \dist(z,A)\le d_0\bigr).
 \label{eq:edge-kernel}
\end{align}
\end{lemma}

\begin{proof}
We use the notation of \cite{KSSV} with
\[
 N=m,\qquad J=[-b,b],\qquad V=V_s:=\frac{2s}{m}\,Q_s .
\]
Then \(e^{-NV}=e^{-2sQ_s}\), and the kernel \(K_{N,V}\) of
\cite[(1.5)]{KSSV} is \(K_s\). Let \(V_0=2Q/t\). This function is real
analytic on \(J\), and \(V_0''\ge2/t\). The conditions
\cite[(1.11)]{KSSV} hold for \(V_0\) with \(a_{V_0}=-a_t\) and
\(b_{V_0}=a_t\): the first by symmetry, and the second because
\[
 \int_{-a}^{a}\frac{u\arctanh u}{\sqrt{a^2-u^2}}\,du
 =\pi\bigl(1-\sqrt{1-a^2}\bigr)\qquad(0<a<1)
\]
and \(\sqrt{1-a_t^2}=1-t\). Thus \(V_0\) satisfies the assumption
(GA)\(_2\) of \cite{KSSV}. Let \(\Omega\) be a neighborhood of \(J\) as
in \cite[Remark~1.1]{KSSV}, with \(\overline\Omega\subset\Omega_0\), and
let \(\mathcal U_0\) be a neighborhood of \(V_0\) in the uniform norm on
\(\Omega\) for which \cite[Theorem~1.3(b)]{KSSV} and
\cite[Lemma~2.4]{KSSV} hold. Since \(m/s\to t\), there is \(\delta>0\)
such that \(V_s\in\mathcal U_0\) for all sufficiently large \(s\) and
all \(Q_s\in\mathcal U\).

For \(V\in\mathcal U_0\), let \([a_V,b_V]\) be the support of its
equilibrium measure, \(\lambda_V\) the affine map of \([-1,1]\) onto
\([a_V,b_V]\), and \(G_V,\rho_V\) the functions of
\cite[(1.14), (1.15)]{KSSV}. By \cite[Lemma~2.4]{KSSV}, \(a_V\) and
\(b_V\) depend continuously on \(V\), and they equal \(\mp a_t\) for
\(V=V_0\). After decreasing \(\mathcal U_0\) and \(\delta\), we can
therefore choose \(J_0\), \(J_1\), and \(d_0\) such that, for some
\(\theta\in(0,1)\) and all \(V\in\mathcal U_0\),
\[
 \lambda_V^{-1}(J_1)\subset[-1+\theta,1-\theta],
 \qquad
 [a_V,b_V]\subset(-b,b),
 \qquad
 \{z:\dist(z,A)\le2d_0\}\subset J_0 .
\]
By Cauchy's estimates and \cite[Lemma~3.3]{KSSV}, after decreasing
\(\mathcal U_0\) once more, the functions \(G_V\),
\(V\in\mathcal U_0\), are bounded above and below by positive constants
on \(\lambda_V^{-1}(J)\).

By \cite[(2.1), (2.2)]{KSSV}, the equilibrium measure of mass one in
the external field \(V_s/2\) on \(J\) has the density
\[
 \chi_s(x)=\frac{2}{b_{V_s}-a_{V_s}}\,
 \rho_{V_s}\bigl(\lambda_{V_s}^{-1}(x)\bigr),
\]
so that \((m/s)\chi_s\) is the density of the equilibrium measure of
mass \(m/s\) in the external field \(Q_s\), and
\[
 m\chi_s(y)=c_s\beta_{s,y}.
\]
The numbers \(\beta_{s,y}\), \(y\in A\), are bounded above and below by
positive constants. In \cite[Theorem~1.8]{KSSV}, take the point
\(\lambda_{V_s}^{-1}(y)\) and the variables \(\beta_{s,y}u\),
\(\beta_{s,y}v\). The two preceding identities turn its conclusion into
\[
 \frac{1}{c_s\beta_{s,y}}
 K_s\Bigl(y+\frac u{c_s},y+\frac v{c_s}\Bigr)
 =\frac{\sin\bigl(\pi\beta_{s,y}(u-v)\bigr)}{\pi\beta_{s,y}(u-v)}
 +O\Bigl(\frac{1+|u|+|v|}{s}\Bigr),
\]
uniformly in \(y\in A\) and in \(V_s\in\mathcal U_0\). This is
\eqref{eq:sine-limit}.

Let \(k\) be the vector-valued function of
\cite[Theorem~1.3(a)]{KSSV} for \(V=V_s\), with a fixed value of the
parameter called \(\delta\) there. On \([-1+\theta,1-\theta]\) it is
bounded uniformly in \(s\) and in \(V_s\). For \(x,z\in J_1\) with
\(|x-z|\ge s^{-1}\), \cite[(1.25)]{KSSV} therefore gives
\(|K_s(x,z)|\le C|x-z|^{-1}+Cs^{-1}\le C|x-z|^{-1}\). For \(x\in J_1\),
\cite[Theorem~1.8]{KSSV} gives \(K_s(x,x)\le Cs\), and so
\(|K_s(x,z)|\le\sqrt{K_s(x,x)K_s(z,z)}\le Cs\) for all \(x,z\in J_1\).
These two bounds give \eqref{eq:bulk-kernel}.

For \eqref{eq:edge-kernel}, let \(x\in[-b,b]\setminus J_0\) and
\(\dist(z,A)\le d_0\), and put \(\xi=\lambda_{V_s}^{-1}(x)\),
\(\zeta=\lambda_{V_s}^{-1}(z)\). Then \(|\xi-\zeta|\) is bounded below
and \(k(\zeta)\) is bounded. In the two intervals around \(\pm1\) the
components of \(k(\xi)\) are
\[
 m^{1/6}\Ai(\varphi)\qquad\text{and}\qquad
 m^{-1/6}\Ai'(\varphi),\qquad \varphi\in\R,\ |\varphi|\le Cm^{2/3},
\]
multiplied by factors that are bounded uniformly in
\(V_s\in\mathcal U_0\), by \cite[(1.22)--(1.24), Lemma~3.3, and
Lemma~A.1(b)]{KSSV}. Moreover, \(|\Ai(\varphi)|\le C\) and
\(|\Ai'(\varphi)|\le C(1+|\varphi|)^{1/4}\) for real \(\varphi\), and in
the remaining part of \(\lambda_{V_s}^{-1}(J)\) the vector \(k(\xi)\) is
bounded. Hence \(|k(\xi)|\le Cm^{1/6}\), and \cite[(1.25)]{KSSV} gives
\(|K_s(x,z)|\le Cm^{1/6}\). Since \(m\le s\) and \(c_s=s/2\), this is
\eqref{eq:edge-kernel}. All constants are uniform in
\(V_s\in\mathcal U_0\) by \cite[Theorem~1.3(b)]{KSSV}.
\end{proof}

\section{Intervals on which the outer nodes produce the field \texorpdfstring{\(Q\)}{Q}}
\label{sec:weighted}

In this section \(I=(x_0-h,x_0+h)\) is an interval with
\(\overline I\subset(-1,1)\), and \(Y\) runs through a sequence of
finite subsets of \([-1,1]\). We write
\[
 N=\#Y,
 \qquad s=\#(Y\cap I),
\]
and we use the coordinate \(u=(x-x_0)/h\) on \(I\). Define
\begin{equation}\label{eq:discrete-field}
 W(u)=\prod_{y\in Y\setminus I}(x_0+hu-y),
 \qquad
 Q_s(u)=-\frac1s\log\frac{W(u)}{W(0)}.
\end{equation}
The zeros of \(W\) are real and of absolute value at least one. Hence
\(W(u)/W(0)>0\) for \(-1<u<1\), and \(Q_s\) extends to a holomorphic
function on the strip \(\Omega_0\), with \(Q_s(0)=0\) and
\begin{equation}\label{eq:field-derivative}
 Q_s'(z)=-\frac hs\sum_{y\in Y\setminus I}\frac1{x_0+hz-y}.
\end{equation}
On \((-1,1)\) the function \(Q_s\) is real and convex.

\begin{proposition}\label{prop:weighted}
For every \(H>1\) there are numbers
\(\epsilon_H,c_H,\delta_H>0\) and \(b_H\in(1/4,1)\) and a bounded open
set \(\Omega_H\) with \([-b_H,b_H]\subset\Omega_H\) and
\(\overline{\Omega_H}\subset\Omega_0\) such that the following holds.
Let \(\mathcal U_H\) be the set of all bounded holomorphic functions
\(F\) on \(\Omega_H\) that are real on \(\Omega_H\cap\R\) and satisfy
\(\sup_{\Omega_H}|F-Q|<\delta_H\). Let \(I\) and the sets \(Y\) be as
above, and let \(d\ge0\) be integers. Suppose that \(s\to\infty\) and
\(d/s\to0\) along the sequence, that \(Q_s\in\mathcal U_H\), and that
\begin{equation}\label{eq:central-count}
 \#\{y\in Y:(y-x_0)/h\in A\}
 \le \frac{s}{4}+\epsilon_H s.
\end{equation}
Then, for all sufficiently large \(s\), there are values
\(v_y\in[-1,1]\), \(y\in Y\), such that every \(p\in\Pi_{N+d}\) with
\(p(y)=v_y\) for all \(y\in Y\) satisfies
\begin{equation}\label{eq:local-measure}
 |\{x\in I:|p(x)|>H\}|\ge c_H|I|.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Choice of the parameters.}
Let \(c,c',c_1,C\) be the constants of Lemma~\ref{lem:bernstein}. Choose
an integer \(\rho\), so large that Lemma~\ref{lem:bernstein} applies,
with
\[
 c'\log\rho>10H
 \qquad\text{and}\qquad
 C\rho^{-3/2}\le1,
\]
and put \(\epsilon_H=1/(16\rho)\), \(R_0=\rho-\sqrt\rho\),
\(\gamma=R_0^{-1/9}\). By \eqref{eq:density}, \(2\pi\psi_t\to\pi\)
uniformly on \(A\) as \(t\to1\). Choose \(t<1\) with \(a_t>1/4\) and
\begin{equation}\label{eq:t-choice}
 \inf_{y\in A}2\pi\psi_t(y)>\pi-2\gamma,
\end{equation}
and put \(\kappa=\min\{(1-t)/2,\,1/(7(\rho+1))\}\). Choose \(b\) with
\(a_{t+\kappa}<b<1\), and let \(J_0,J_1,\Omega,\delta,d_0\) and \(C\) be
as in Lemma~\ref{lem:kernel} for these \(t\) and \(b\). After
decreasing \(\delta\) we may assume in addition that, for all
\(Q_s\in\mathcal U\) and all sufficiently large \(s\),
\begin{align}
 &\pi-3\gamma<\pi\beta_{s,y}\le2\pi\qquad(y\in A),
 \label{eq:type-bound}\\
 &Q_s''\ge\tfrac12\ \text{ on }[-b,b],
 \label{eq:convexity}
\end{align}
and that there is \(b'<b\) such that, for every \(\tau\in[t/2,t+\kappa]\),
the equilibrium measure of mass \(\tau\) in the external field \(Q_s\)
on \([-b,b]\) is supported in \([-b',b']\) and has a continuous density.
Indeed, \(\beta_{s,y}\to2\psi_t(y)\) uniformly on \(A\) as
\(\delta\to0\) and \(s\to\infty\), by the formulas
\cite[(1.14), (1.15)]{KSSV} and \cite[Lemma~2.4]{KSSV}, so that
\eqref{eq:type-bound} follows from \eqref{eq:t-choice};
\eqref{eq:convexity} follows from \(Q''\ge1\) and Cauchy's
estimates; and the last assertion follows from
Lemma~\ref{lem:equilibrium}, by which the support for the field \(Q\)
is \([-a_\tau,a_\tau]\subset[-a_{t+\kappa},a_{t+\kappa}]\), and from
\cite[Lemma~2.4]{KSSV} applied to the fields \(2Q/\tau\),
\(\tau\in[t/2,t+\kappa]\), which form a compact family. We put
\(b_H=b\), \(\Omega_H=\Omega\), and \(\delta_H=\delta\), so that
\(\mathcal U_H=\mathcal U\).

By \eqref{eq:bernstein-integral}, choose \(T\ge\rho\) with
\(2C(T-R_0)^{-2}<1/20\). Let \(C_1\) be the constant in
\eqref{eq:weighted-tail} below, which depends only on the choices made
so far. Choose \(R>\max\{\rho+1,2T\}\) and then \(\Delta>2R\) such that
\begin{equation}\label{eq:tail-choice}
 2C_1\sum_{j=0}^{\infty}
 \frac{1}{1+R+j\Delta}\,
 \frac{1}{(1+\kappa(R+j\Delta))^{6}}<\frac1{10}.
\end{equation}
All these parameters depend only on \(H\). In the rest of the proof,
\(s\) is large, and \(o(1)\) denotes a quantity that tends to zero as
\(s\to\infty\).

\emph{Selection of blocks.}
For \(z\in Y\cap I\), call \(c_s(z-x_0)/h\) a rescaled node. Partition
the interval \(c_sA\), of length \(s/4\), into half-open blocks of
length \(2\rho\), discarding an incomplete block at the right end; there
are \(M\ge s/(8\rho)-1\) blocks. Call a block good if it contains at
most \(2\rho+1\) rescaled nodes. If \(M_0\) is the number of good
blocks, then \eqref{eq:central-count} gives
\[
 (M-M_0)(2\rho+2)
 \le \frac{s}{4}+\epsilon_H s,
 \qquad\text{hence}\qquad
 M_0\ge\frac{3s}{32\rho(\rho+1)}-1 .
\]
Taking the good blocks whose index lies in a suitable residue class
modulo \(\lceil\Delta/(2\rho)\rceil+1\), we obtain good blocks with
centers \(c_sy_1<\dots<c_sy_K\), where \(y_j\in A\), such that
\begin{equation}\label{eq:separation}
 c_s|y_i-y_j|\ge\Delta\quad(i\ne j),
 \qquad K\ge c_2s,
\end{equation}
with \(c_2>0\) depending only on \(H\). Let \(\Gamma_j\subset[-\rho,\rho)\)
be the set of the numbers \(\tilde z-c_sy_j\), where \(\tilde z\) runs
through the rescaled nodes in the \(j\)-th of these blocks, and let
\(g_j=g_{\Gamma_j}\) be the function of Lemma~\ref{lem:bernstein}.

\emph{Approximation by weighted polynomials.}
Let \(m=\lfloor ts\rfloor\), \(c_s=s/2\), and let \(K_s\) be the kernel
\eqref{eq:kernel} for the function \(Q_s\) of \eqref{eq:discrete-field}.
Define
\begin{equation}\label{eq:kernel-integral}
 G_{s,j}(u)=\int_{-T}^{T}
 g_j(v)\,\frac{1}{c_s}K_s\Bigl(u,y_j+\frac v{c_s}\Bigr)\,dv.
\end{equation}
This is \(e^{-sQ_s(u)}\) times a polynomial in \(u\) of degree at most
\(m-1\), and we regard it as a function on \((-1,1)\). The function
\(g_j\) belongs to \(L^2(\R)\) and has exponential type at most
\(\pi-4\gamma<\pi\beta_{s,y_j}\), by \eqref{eq:type-bound}. By the
Paley--Wiener theorem,
\[
 \int_{\R}g_j(v)
 \frac{\sin\bigl(\pi\beta_{s,y_j}(\xi-v)\bigr)}{\pi(\xi-v)}\,dv=g_j(\xi)
 \qquad(\xi\in\R).
\]
The part of this integral over \(|v|>T\) is at most
\(\beta_{s,y_j}\int_{|v|>T}|g_j|<1/20\) in absolute value, by
\eqref{eq:bernstein-integral}, \eqref{eq:type-bound}, and the
choice of \(T\). Together with \eqref{eq:sine-limit} and the bound
\(\norm{g_j}_{L^1(\R)}\le C_\rho\), this gives
\begin{equation}\label{eq:kernel-approximation}
 \sup_{|\xi|\le R}\,
 \Bigl|G_{s,j}\Bigl(y_j+\frac{\xi}{c_s}\Bigr)-g_j(\xi)\Bigr|<\frac1{10}
\end{equation}
for all large \(s\) and all \(j\).

\emph{A polynomial factor.}
To obtain summable bounds away from \(y_j\), we multiply \(G_{s,j}\) by
a polynomial of Jackson type. Let \(k=\lfloor\kappa s/6\rfloor\) and
\[
 D_k(\theta)=\frac{\sin((k+1/2)\theta)}{(2k+1)\sin(\theta/2)},
\]
a trigonometric polynomial of degree \(k\) with \(D_k(0)=1\) and
\(|D_k|\le1\). Write \(u=\cos\theta\) and \(y_j=\cos\alpha_j\) with
\(\theta,\alpha_j\in[0,\pi]\), and define
\begin{equation}\label{eq:jackson}
 L_{s,j}(u)=D_k(\theta-\alpha_j)^{6}+D_k(\theta+\alpha_j)^{6}.
\end{equation}
The right side is an even trigonometric polynomial in \(\theta\) of
degree at most \(6k\), so \(L_{s,j}\in\Pi_{6k}\). Since \(y_j\in A\),
the number \(\theta+\alpha_j\) stays at a fixed distance from
\(2\pi\Z\), and \(|\theta-\alpha_j|\ge|u-y_j|\). Using
\(|D_k(\theta)|\le C(1+k|\theta|)^{-1}\) for \(|\theta|\le\pi\), we
obtain, for \(u\in[-1,1]\),
\begin{equation}\label{eq:jackson-upper}
 0\le L_{s,j}(u)\le
 C(1+\kappa s|u-y_j|)^{-6}+Cs^{-6},
 \qquad
 L_{s,j}(u)\le1+Cs^{-6}.
\end{equation}
If \(|c_s(u-y_j)|\le\rho+1\), then \(|\theta-\alpha_j|\le4|u-y_j|\) and
\((k+\frac12)|\theta-\alpha_j|\le2\kappa(\rho+1)\) for large \(s\), and
since \(D_k(\theta)\ge1-((k+\frac12)\theta)^2/6\) for such \(\theta\),
the choice of \(\kappa\) gives
\begin{equation}\label{eq:jackson-lower}
 L_{s,j}(u)\ge\frac9{10}
 \qquad\bigl(|c_s(u-y_j)|\le\rho+1\bigr).
\end{equation}
Put
\[
 F_{s,j}=G_{s,j}L_{s,j}=e^{-sQ_s}P_{s,j},
 \qquad
 P_{s,j}\in\Pi_{m'},\quad m'=m-1+6k<(t+\kappa)s .
\]

\emph{Bounds for \(F_{s,j}\).}
Let \(u\in J_1\) with \(|c_s(u-y_j)|>2T\). For \(|v|\le T\) the point
\(y_j+v/c_s\) lies in \(J_1\) and
\(|u-y_j-v/c_s|\ge|u-y_j|/2\). Hence \eqref{eq:bulk-kernel},
\(\norm{g_j}_{L^1(\R)}\le C_\rho\), and \eqref{eq:jackson-upper} give
\begin{equation}\label{eq:weighted-tail}
 |F_{s,j}(u)|
 \le C_1(1+|c_s(u-y_j)|)^{-1}
       (1+\kappa|c_s(u-y_j)|)^{-6}
 +C_1s^{-6}.
\end{equation}
Let \(u\in[-b,b]\setminus J_0\). Then \(|u-y_j|\) is bounded below, and
\eqref{eq:edge-kernel} and \eqref{eq:jackson-upper} give
\begin{equation}\label{eq:weighted-edge}
 |F_{s,j}(u)|\le C_2s^{-6-5/6},
\end{equation}
where \(C_2\), like \(C_3\) and \(c_3\) below, depends only on \(H\).

It remains to consider \(b<|u|<1\). Let \(\sigma\) be the equilibrium
measure of mass \(m'/s\) in the external field \(Q_s\) on \([-b,b]\),
and let \(\omega_s\) be the value of \(Q_s-V_\sigma\) on \(\supp\sigma\).
By the choice of \(\delta_H\), \(\supp\sigma\subset[-b',b']\) and
\(V_\sigma\) is continuous. The function
\(\log|P_{s,j}|-sV_\sigma\) is subharmonic in \(\C\setminus\supp\sigma\)
and bounded above near infinity, because
\(\deg P_{s,j}\le m'=s\sigma(\R)\), and on \(\supp\sigma\) it is equal
to \(\log|F_{s,j}|+s\omega_s\). By the maximum principle, for
\(u\in(-1,1)\),
\begin{equation}\label{eq:weighted-maximum}
 |F_{s,j}(u)|
 \le \max_{\supp\sigma}|F_{s,j}|\;
 e^{-s(Q_s(u)-V_\sigma(u)-\omega_s)}.
\end{equation}
On \(\supp\sigma\cap J_0\) we have \(|G_{s,j}|\le CC_\rho\) by
\eqref{eq:bulk-kernel}, and on \(\supp\sigma\setminus J_0\) the same
bound holds by \eqref{eq:edge-kernel}. With \eqref{eq:jackson-upper}
this gives
\begin{equation}\label{eq:support-bound}
 \max_{\supp\sigma}|F_{s,j}|\le C_3 .
\end{equation}
Put \(\phi_s=Q_s-V_\sigma-\omega_s\) and \(\sigma_+=\max\supp\sigma\).
Then \(\phi_s\ge0\) on \([-b,b]\) and \(\phi_s(\sigma_+)=0\), so the
right derivative of \(\phi_s\) at \(\sigma_+\) is nonnegative. On
\((\sigma_+,1)\) we have \(V_\sigma''<0\) and \(Q_s''\ge0\), and
\(Q_s''\ge1/2\) on \((\sigma_+,b]\) by \eqref{eq:convexity}.
Hence \(\phi_s\) is convex and nondecreasing on \([\sigma_+,1)\), and
\(\phi_s(b)\ge(b-\sigma_+)^2/4\ge(b-b')^2/4\). The same argument applies
to the left of \(\supp\sigma\). By \eqref{eq:weighted-maximum} and
\eqref{eq:support-bound},
\begin{equation}\label{eq:weighted-exterior}
 |F_{s,j}(u)|\le C_3e^{-c_3s}
 \qquad(b<|u|<1).
\end{equation}

\emph{Sums over \(j\).}
Let \(u\in(-1,1)\). By \eqref{eq:separation} and \(\Delta>2R\), at most
one index \(j\) satisfies \(|c_s(u-y_j)|\le R\), and the remaining
indices can be numbered, on each side of \(u\), so that the \(l\)-th of
them satisfies \(|c_s(u-y_j)|\ge R+(l-1)\Delta\). Since \(R>2T\) and
\(K\le s\), the bounds \eqref{eq:weighted-tail},
\eqref{eq:weighted-edge}, \eqref{eq:weighted-exterior}, and the choice
\eqref{eq:tail-choice} of \(\Delta\) give
\begin{equation}\label{eq:sum}
 \sum_{j:\,|c_s(u-y_j)|>R}|F_{s,j}(u)|\le\frac1{10}+o(1)
\end{equation}
uniformly in \(u\in(-1,1)\); note that for \(u\notin J_1\) the sum
extends over all \(j\).

Let \(z\in Y\cap I\) and \(u=(z-x_0)/h\), and suppose that
\(|c_s(u-y_j)|\le R\) for some \(j\). Put \(\xi=c_s(u-y_j)\). If the
rescaled node \(c_su\) lies in the \(j\)-th block, then
\(\xi\in\Gamma_j\) and \(|g_j(\xi)|\le1\) by
\eqref{eq:bernstein-norm}. Otherwise \(|\xi|\ge\rho\), and
\(|g_j(\xi)|\le C(\rho-R_0)^{-3}=C\rho^{-3/2}\le1\) by
\eqref{eq:bernstein-tail}. In both cases
\eqref{eq:kernel-approximation} and \eqref{eq:jackson-upper} give
\(|F_{s,j}(u)|\le11/10+o(1)\). With \eqref{eq:sum} we conclude that,
for large \(s\),
\begin{equation}\label{eq:node-sum}
 \max_{z\in Y\cap I}\sum_{j=1}^K
 \left|F_{s,j}\left(\frac{z-x_0}{h}\right)\right|\le2.
\end{equation}

\emph{Conclusion.}
Since \(e^{-sQ_s(u)}=W(u)/W(0)\), the function
\[
 B_j(x)=F_{s,j}\left(\frac{x-x_0}{h}\right)
\]
is a polynomial in \(x\) which vanishes on \(Y\setminus I\) and has
degree at most
\begin{equation}\label{eq:degree}
 N-s+m'\le N-1.
\end{equation}
By \eqref{eq:node-sum}, and because the \(B_j\) vanish on
\(Y\setminus I\), the first condition in \eqref{eq:signs-hypothesis}
holds. By Lemma~\ref{lem:bernstein} there is an interval
\(\tilde J_j\subset(-\rho,\rho)\setminus\Gamma_j\) of length \(c_1\) on
which \(g_j\ge c'\log\rho>10H\). Let
\[
 J_j=\{x_0+h(y_j+\xi/c_s):\xi\in\tilde J_j\}\subset I .
\]
This interval has length \(c_1|I|/s\), lies in the image of the \(j\)-th
block, and contains no point of \(Y\). On \(J_j\),
\eqref{eq:kernel-approximation} and \eqref{eq:jackson-lower} give
\(B_j\ge\frac9{10}\bigl(10H-\frac1{10}\bigr)\), while
\(\sum_{i\ne j}|B_i|\le\frac1{10}+o(1)\) by \eqref{eq:sum}. Thus the
second condition in \eqref{eq:signs-hypothesis} holds for large \(s\).
Lemma~\ref{lem:signs} now provides values \(v_y\in[-1,1]\), \(y\in Y\),
such that every \(p\in\Pi_{N+d}\) with \(p(y)=v_y\) on \(Y\) satisfies
\(|p|>H\) on \(J_j\) for at least \((K-d-1)/2\) indices \(j\). Since
\(K\ge c_2s\) and \(d=o(s)\), this number is at least \(c_2s/4\) for
large \(s\), and \eqref{eq:local-measure} follows with
\(c_H=c_1c_2/4\).
\end{proof}

\section{Intervals with small node density}\label{sec:sparse}

\begin{proposition}\label{prop:sparse}
For every \(H>1\) there is \(c_H>0\) with the following property.
Let \(I\) be an open interval with \(\overline I\subset(-1,1)\), let
\(I^\theta=\arccos I\subset(0,\pi)\), and suppose that
\[
 \max_{\theta\in\overline{I^\theta}}\sin\theta
 \le2\min_{\theta\in\overline{I^\theta}}\sin\theta .
\]
Let \(Y\) run through a sequence of finite subsets of \([-1,1]\) with
\(N=\#Y\to\infty\) and
\begin{equation}\label{eq:sparse-count}
 \#(Y\cap I)\le\frac{N|I^\theta|}{2\pi},
\end{equation}
and let \(d\ge0\) be integers with \(d/N\to0\).
Then, for all sufficiently large \(N\), there are values
\(v_y\in[-1,1]\), \(y\in Y\), such that every \(p\in\Pi_{N+d}\) with
\(p(y)=v_y\) for all \(y\in Y\) satisfies
\begin{equation}\label{eq:sparse-measure}
 |\{x\in I:|p(x)|>H\}|\ge c_H|I|.
\end{equation}
\end{proposition}

\begin{proof}
Let \(c',c_1,C\) be the constants of Lemma~\ref{lem:bernstein}. Choose
an integer \(\rho\), so large that Lemma~\ref{lem:bernstein} applies,
with \(c'\log\rho>10H\) and \(C\rho^{-3/2}\le1\), and then choose
\(\Delta>4\rho\) such that
\begin{equation}\label{eq:sparse-tail-choice}
 2C\sum_{l=1}^{\infty}\Bigl(\frac{l\Delta}{2}-\rho\Bigr)^{-3}<\frac1{10}.
\end{equation}
For \(y=\cos\theta\in Y\), with \(\theta\in[0,\pi]\), call \(N\theta/\pi\)
a rescaled node. The map \(\theta\mapsto N\theta/\pi\) takes
\(I^\theta\) to an interval of length \(L=N|I^\theta|/\pi\), which we
partition into half-open blocks of length \(2\rho\), discarding an
incomplete block at the right end. Let \(M\) be the number of blocks, so
that \(L<2\rho(M+1)\), and let \(M_1\) be the number of blocks
containing at least \(2\rho+2\) rescaled nodes. By
\eqref{eq:sparse-count},
\[
 M_1(2\rho+2)\le \frac L2<\rho(M+1),
 \qquad\text{hence}\qquad
 M_1<\frac{M+1}{2}.
\]
Thus at least \((M-1)/2\) blocks contain at most \(2\rho+1\) rescaled
nodes. Since \(M\to\infty\), we can select, for large \(N\), such blocks
with centers \(a_1<\dots<a_K\) satisfying
\[
 a_{j+1}-a_j\ge\Delta,
 \qquad K\ge c_2N|I^\theta|,
\]
with \(c_2>0\) depending only on \(H\). Let
\(\Gamma_j\subset[-\rho,\rho)\) be the set of the numbers \(v-a_j\),
where \(v\) runs through the rescaled nodes in the \(j\)-th of these
blocks, and let \(g_j=g_{\Gamma_j}\) be the function of
Lemma~\ref{lem:bernstein}. Define
\begin{equation}\label{eq:periodization}
 \Phi_j(\theta)=
 \sum_{\ell\in\Z}
 \left[
 g_j\left(\frac{N\theta}{\pi}-a_j+2N\ell\right)
 +g_j\left(-\frac{N\theta}{\pi}-a_j+2N\ell\right)
 \right].
\end{equation}
By \eqref{eq:bernstein-tail} the series converges uniformly on compact
sets, and \(\Phi_j\) is real, even, and \(2\pi\)-periodic. Its Fourier
coefficient of index \(k\) is a combination of the values of the Fourier
transform of \(g_j\) at \(\pm\pi k/N\), and these vanish for
\(\pi|k|/N>\pi-4\gamma\) by the Paley--Wiener theorem. Hence \(\Phi_j\)
is an even trigonometric polynomial of degree less than \(N\), and
\[
 B_j(x)=\Phi_j(\arccos x)
\]
belongs to \(\Pi_{N-1}\).

The point \(\pi a_j/N\) lies in \(I^\theta\), whose closure is contained
in \((0,\pi)\). Consequently, for \(\theta\in[0,\pi]\), the arguments of
all terms in \eqref{eq:periodization} other than
\(g_j(N\theta/\pi-a_j)\) have absolute value at least
\(c_IN\max\{1,|\ell|\}\), with \(c_I>0\) depending only on \(I\), and
\eqref{eq:bernstein-tail} gives
\begin{equation}\label{eq:periodization-error}
 \Bigl|\Phi_j(\theta)-g_j\Bigl(\frac{N\theta}{\pi}-a_j\Bigr)\Bigr|
 \le C_IN^{-3}
 \qquad(\theta\in[0,\pi])
\end{equation}
for large \(N\), with \(C_I\) depending only on \(I\) and \(H\). Since
\(K\le N\), the sum of these errors over \(j\) is \(O(N^{-2})\).

Let \(v\in\R\), and let \(j_0\) be an index for which \(|v-a_j|\) is
smallest. For \(i\ne j_0\) we have
\(|v-a_i|\ge|a_i-a_{j_0}|/2\ge|i-j_0|\Delta/2\ge2\rho\), so
\eqref{eq:bernstein-tail} and \eqref{eq:sparse-tail-choice} give
\begin{equation}\label{eq:sparse-sum}
 \sum_{i\ne j_0}|g_i(v-a_i)|<\frac1{10}.
\end{equation}
If \(v\) is a rescaled node, then either \(v\) lies in the block with
center \(a_{j_0}\), so that \(v-a_{j_0}\in\Gamma_{j_0}\) and
\(|g_{j_0}(v-a_{j_0})|\le1\) by \eqref{eq:bernstein-norm}, or
\(|v-a_{j_0}|\ge\rho\) and
\(|g_{j_0}(v-a_{j_0})|\le C\rho^{-3/2}\le1\) by
\eqref{eq:bernstein-tail}. With \eqref{eq:periodization-error} and
\eqref{eq:sparse-sum} it follows that, for large \(N\),
\begin{equation}\label{eq:sparse-node-sum}
 \max_{y\in Y}\sum_{j=1}^K|B_j(y)|\le2.
\end{equation}
By Lemma~\ref{lem:bernstein} there is an interval
\(\tilde J_j\subset(-\rho,\rho)\setminus\Gamma_j\) of length \(c_1\) on
which \(g_j\ge c'\log\rho>10H\). Let
\[
 J_j=\{\cos\theta:N\theta/\pi-a_j\in\tilde J_j\}\subset I .
\]
This interval contains no point of \(Y\), and on it
\(B_j\ge10H-o(1)\) and \(\sum_{i\ne j}|B_i|\le\frac1{10}+o(1)\), by
\eqref{eq:periodization-error} and \eqref{eq:sparse-sum}. Thus
\eqref{eq:signs-hypothesis} holds for large \(N\), for the intervals
\(J_j\) and the polynomials \(B_j\) numbered in the reverse order, so
that the intervals are numbered from left to right.
Lemma~\ref{lem:signs} provides values \(v_y\in[-1,1]\), \(y\in Y\), such
that every \(p\in\Pi_{N+d}\) with \(p(y)=v_y\) on \(Y\) satisfies
\(|p|>H\) on \(J_j\) for at least \((K-d-1)/2\) indices \(j\); since
\(d=o(N)\), this number is at least \(c_2N|I^\theta|/4\) for large
\(N\). Each \(\arccos J_j\) has length \(\pi c_1/N\), so the set
\(\{x\in I:|p(x)|>H\}\) has measure at least
\[
 \frac{\pi c_1c_2}{4}\,|I^\theta|\min_{\overline{I^\theta}}\sin\theta
 \ge\frac{\pi c_1c_2}{8}\,|I^\theta|\max_{\overline{I^\theta}}\sin\theta
 \ge\frac{\pi c_1c_2}{8}\,|I| .
\]
This proves \eqref{eq:sparse-measure}.
\end{proof}

\section{Arbitrary node arrays}
\label{sec:arbitrary}

Let \((X_n)\) and \((r_n)\) be as in Theorem~\ref{thm:main}. There are
an infinite set \(\mathcal N\) of positive integers and a Borel
probability measure \(\nu\) on \([-1,1]\) such that
\begin{equation}\label{eq:weak-limit}
 \nu_n=\frac1n\sum_{x\in X_n}\delta_x
 \longrightarrow\nu
 \quad\text{weakly as }n\to\infty,\ n\in\mathcal N .
\end{equation}
In this section and the next, \(n\) is restricted to \(\mathcal N\), and
all limits are taken along \(\mathcal N\). We fix \(H>1\). The letter
\(S\) denotes a finite subset of \([-1,1]\), and
\[
 Y_n=X_n\setminus S,\qquad N_n=\#Y_n\ge n-\#S .
\]
The measures \(\frac1n\sum_{y\in Y_n}\delta_y\) also converge weakly to
\(\nu\). Put
\[
 V=V_\nu,\qquad
 m_0=\inf_{\supp\nu}V\in[-\infty,\infty).
\]
The function \(V\) belongs to \(L^1[-1,1]\), and
\[
 V(x)\ge m_0\qquad(x\in[-1,1]).
\]
To see this for \(x\notin\supp\nu\), let \((a,b)\) be a component of
\([-1,1]\setminus\supp\nu\) with \(a,b\in\supp\nu\). The function \(V\)
is concave on \((a,b)\), and \(V(x)\to V(a)\) as \(x\downarrow a\) and
\(V(x)\to V(b)\) as \(x\uparrow b\) by monotone convergence; hence
\(V\ge\min\{V(a),V(b)\}\ge m_0\) on \((a,b)\). On a component of the
form \((b,1]\), \(V\) is increasing and \(V(x)\to V(b)\) as
\(x\downarrow b\), and similarly for a component of the form \([-1,a)\).

\subsection{Points at which \texorpdfstring{\(V>m_0\)}{V > m0}}
\label{subsec:above}

For \(\tau\in\R\) and \(\eta>0\), let
\[
 D_{\tau,\eta}=\{x\in[-1,1]:V(x)>\tau+3\eta\}.
\]
Fix \(\tau>m_0\), \(\eta>0\), and \(S\). By the definition of \(m_0\)
there is \(z\in\supp\nu\) with \(V(z)\le\tau\). Every neighborhood of
\(z\) has positive \(\nu\)-measure, so there are \(z_n\in Y_n\) with
\(z_n\to z\). Let
\[
 P_n=P_{Y_n},
 \qquad
 \ell_n(x)=\frac{P_n(x)}{(x-z_n)P_n'(z_n)} ,
\]
so that \(\ell_n\) is the polynomial of degree \(N_n-1\) with
\(\ell_n(z_n)=1\) which vanishes at the other points of \(Y_n\). We have
\begin{equation}\label{eq:potential-limits}
 \limsup_{n\to\infty}\frac1n\log|P_n'(z_n)|\le V(z),
 \qquad
 \frac1n\log|P_n|\longrightarrow V
 \quad\text{in }L^1[-1,1].
\end{equation}
For the first assertion, let \(j\ge1\) and
\(k_j(x,y)=\max\{\log|x-y|,-j\}\). Then
\[
 \frac1n\log|P_n'(z_n)|
 =\frac1n\sum_{y\in Y_n,\,y\ne z_n}\log|z_n-y|
 \le\frac1n\sum_{y\in Y_n}k_j(z_n,y)+\frac jn .
\]
Since \(k_j\) is continuous, the right side tends to
\(\int k_j(z,y)\,d\nu(y)\) as \(n\to\infty\), and this integral
decreases to \(V(z)\) as \(j\to\infty\). For the second assertion, note
that \(y\mapsto\log|\cdot-y|\) is a continuous map from \([-1,1]\) into
\(L^1[-1,1]\), and that \(\frac1n\log|P_n|\) and \(V\) are the integrals
of this map with respect to \(\frac1n\sum_{y\in Y_n}\delta_y\) and
\(\nu\).

By \eqref{eq:potential-limits} there are sets \(\Xi_n\subset[-1,1]\)
with \(|\Xi_n|\to0\) such that \(\frac1n\log|P_n(x)|\ge V(x)-\eta/2\)
for \(x\notin\Xi_n\), and \(\frac1n\log|P_n'(z_n)|\le\tau+\eta/2\) for
large \(n\). Since \(|x-z_n|\le2\), it follows that, for large \(n\),
\begin{equation}\label{eq:fundamental-growth}
 |\ell_n(x)|\ge e^{\eta n}
 \qquad(x\in D_{\tau,\eta}\setminus\Xi_n).
\end{equation}
Consider the values \(1\) at \(z_n\) and \(0\) at the other points of
\(Y_n\). Every \(p\in\Pi_{n+r_n}\) taking these values on \(Y_n\) has
the form
\begin{equation}\label{eq:fundamental-factor}
 p=\ell_nq,\qquad q(z_n)=1,\qquad
 \deg q\le n+r_n-(N_n-1)\le r_n+\#S+1 .
\end{equation}
Let \(\lambda>0\), and suppose that \(|p|\le H\) on a subset of
\(D_{\tau,\eta}\) of measure at least \(\lambda\). If \(n\) is so large
that \(|\Xi_n|\le\lambda/2\), then \(|q|\le He^{-\eta n}\) on a subset
of \([-1,1]\) of measure at least \(\lambda/2\), by
\eqref{eq:fundamental-growth}, and Remez's inequality
\cite[p.~93, (3)--(4)]{Remez36} gives
\[
 1=|q(z_n)|\le He^{-\eta n}\,T_{\deg q}\Bigl(\frac8\lambda-1\Bigr)
 \le He^{-\eta n}\Bigl(\frac{16}{\lambda}\Bigr)^{r_n+\#S+1},
\]
where \(T_k\) is the Chebyshev polynomial of degree \(k\). Since
\(r_n=o(n)\), this is impossible for large \(n\). Hence, for every
\(\lambda>0\) and all sufficiently large \(n\), every \(p\in\Pi_{n+r_n}\)
taking the above values on \(Y_n\) satisfies
\begin{equation}\label{eq:set-measure}
 |\{x\in D_{\tau,\eta}:|p(x)|\le H\}|<\lambda .
\end{equation}
Now let \(x\) be a density point of \(D_{\tau,\eta}\), and let \(I\) be
an open interval containing \(x\), so short that
\(|I\cap D_{\tau,\eta}|\ge\frac34|I|\). Applying
\eqref{eq:set-measure} with \(\lambda=|I|/4\), we see that
for every \(S\) and all sufficiently large \(n\) there are values in
\(\{0,1\}\) on \(Y_n\) such that every \(p\in\Pi_{n+r_n}\) taking these
values on \(Y_n\) satisfies
\begin{equation}\label{eq:interval-measure}
 |\{y\in I:|p(y)|>H\}|\ge\tfrac12|I| .
\end{equation}
The set \(\{V>m_0\}\) is the union of the sets \(D_{\tau,\eta}\) over
all rational \(\tau>m_0\) and \(\eta>0\). Hence almost every point of
\(\{V>m_0\}\) is a density point of one of these sets. If
\(m_0=-\infty\), then \(\{V>m_0\}=\{V>-\infty\}\) has full measure in
\([-1,1]\).

\subsection{Points at which \texorpdfstring{\(V=m_0\)}{V = m0}}
\label{subsec:minimum}

Suppose that \(m_0>-\infty\), and let
\[
 E=\{x\in(-1,1):V(x)=m_0\}.
\]
By the differentiation theorem for measures, at almost every
\(x_0\in(-1,1)\) the limit
\[
 w(x_0)=\lim_{h\downarrow0}\frac{\nu(x_0-h,x_0+h)}{2h}
\]
exists and is finite, \(x_0\) is a Lebesgue point of the density of the
absolutely continuous part of \(\nu\), with value \(w(x_0)\), and the
singular part \(\nu_{\mathrm s}\) of \(\nu\) satisfies
\(\nu_{\mathrm s}(x_0-h,x_0+h)=o(h)\).

Let \(x_0\) be such a point with \(w(x_0)=0\). Every sufficiently short
open interval \(I\) containing \(x_0\) satisfies
\(\overline I\subset(-1,1)\), the condition on \(\sin\theta\) in
Proposition~\ref{prop:sparse}, and \(\nu(\overline I)<|I|/(2\pi)\).
Let \(I\) be such an interval, and let \(S\) be given. Since
\(|I^\theta|\ge|I|\) and
\(\limsup_n\#(Y_n\cap I)/N_n\le\nu(\overline I)\), the sets \(Y_n\)
satisfy \eqref{eq:sparse-count} for large \(n\). Moreover,
\(n+r_n=N_n+d_n\) with \(d_n=r_n+\#(X_n\cap S)=o(N_n)\). Hence
Proposition~\ref{prop:sparse} applies to \(I\), the sets \(Y_n\), and
the integers \(d_n\).

The points with \(w(x_0)>0\) are treated by means of
Proposition~\ref{prop:weighted}; its hypotheses are verified in the next
two lemmas.

\begin{lemma}\label{lem:outer-potential}
Suppose that \(m_0>-\infty\). Let \(x_0\) be a density point of \(E\)
with the properties stated above and with \(w=w(x_0)>0\). For small
\(h>0\), put
\[
 I_h=(x_0-h,x_0+h),\qquad a_h=\nu(I_h),
\]
let \(\mu_h\) be the image of \(\nu|_{I_h}/a_h\) under
\(x\mapsto(x-x_0)/h\), and let
\[
 U_h(u)=-\frac1{a_h}
 \int_{[-1,1]\setminus I_h}\log|x_0+hu-y|\,d\nu(y)
 \qquad(-1<u<1).
\]
Then, as \(h\downarrow0\), \(a_h/(2wh)\to1\), the measures \(\mu_h\)
converge weakly to the measure \(du/2\) on \((-1,1)\),
\begin{equation}\label{eq:inner-potential}
 V_{\mu_h}\longrightarrow Q-1
 \quad\text{in }L^1(-1,1),
\end{equation}
and
\begin{equation}\label{eq:field-limit}
 U_h(u)-U_h(0)\longrightarrow Q(u)
 \quad\text{locally uniformly on }(-1,1).
\end{equation}
Moreover, \(U_h-U_h(0)\) extends to a holomorphic function
\(\widetilde U_h\) on \(\Omega_0\), and
\(\widetilde U_h\to Q\) locally uniformly on \(\Omega_0\).
\end{lemma}

\begin{proof}
The first two assertions follow from the properties of \(x_0\). The
logarithmic potential of \(du/2\) on \((-1,1)\) is \(Q-1\), so
\eqref{eq:inner-potential} follows from the weak convergence of
\(\mu_h\) and the continuity of \(y\mapsto\log|\cdot-y|\) as a map from
\([-1,1]\) into \(L^1(-1,1)\).

Let \(u\in(-1,1)\) with \(x_0+hu\in E\). Splitting the integral that
defines \(V(x_0+hu)=m_0\) into the parts over \(I_h\) and over its
complement, we obtain
\begin{equation}\label{eq:outer-identity}
 U_h(u)+\frac{m_0}{a_h}-\log h=V_{\mu_h}(u).
\end{equation}
The set of these \(u\) has measure \(2-o(1)\), because \(x_0\) is a
density point of \(E\). Hence, by \eqref{eq:inner-potential}, the
functions on the left of \eqref{eq:outer-identity} converge in measure
on \((-1,1)\) to \(Q-1\). These functions are convex, and a sequence of
convex functions on an open interval that converges on a dense set to a
finite function converges locally uniformly. Applying this to
subsequences that converge almost everywhere, we find that the left side
of \eqref{eq:outer-identity} converges to \(Q-1\) locally uniformly on
\((-1,1)\). Subtracting the values at \(u=0\) gives
\eqref{eq:field-limit}.

For \(y\notin I_h\), write \(\xi=(y-x_0)/h\), so that \(|\xi|\ge1\).
Define \(\widetilde U_h\) on \(\Omega_0\) by \(\widetilde U_h(0)=0\) and
\[
 \widetilde U_h'(z)
 =-\frac{h}{a_h}\int_{[-1,1]\setminus I_h}
   \frac{d\nu(y)}{x_0+hz-y}.
\]
Then \(\widetilde U_h=U_h-U_h(0)\) on \((-1,1)\), and
\[
 \widetilde U_h''(z)
 =\frac1{a_h}\int_{[-1,1]\setminus I_h}\frac{d\nu(y)}{(z-\xi)^2}.
\]
Let \(Z\subset\Omega_0\) be compact, and let \(Z_1\subset(-1,1)\) be a
compact interval whose interior contains \(\re Z\cup\{0\}\). There is
\(\ell>0\) such that the functions \(v\mapsto(v-\xi)^{-2}\),
\(|\xi|\ge1\), satisfy \((u-\xi)^{-2}\le C_\ell(v-\xi)^{-2}\) for
\(u\in Z_1\) and \(|v-u|\le\ell\). Hence, for \(u\in Z_1\),
\[
 U_h''(u)
 \le \frac{C_\ell}{2\ell}\int_{u-\ell}^{u+\ell}U_h''(v)\,dv
 =\frac{C_\ell}{2\ell}\bigl(U_h'(u+\ell)-U_h'(u-\ell)\bigr).
\]
By \eqref{eq:field-limit} and convexity, the derivatives \(U_h'\)
are bounded on compact subsets of \((-1,1)\) uniformly in \(h\);
therefore so are the functions \(U_h''\) on \(Z_1\). Since
\(|z-\xi|^{-2}\le(\re z-\xi)^{-2}\), we have
\(|\widetilde U_h''(z)|\le U_h''(\re z)\), and so the functions
\(\widetilde U_h''\) are uniformly bounded on \(\{z:\re z\in Z_1\}\).
Integrating twice from \(0\), and using the bound for
\(\widetilde U_h'(0)=U_h'(0)\), we see that the functions
\(\widetilde U_h\) are uniformly bounded on \(Z\). They therefore form a
normal family on \(\Omega_0\). By \eqref{eq:field-limit} every
limit of a subsequence coincides with \(Q\) on \((-1,1)\), hence on
\(\Omega_0\).
\end{proof}

\begin{lemma}\label{lem:discrete-field}
Let \(x_0\) and \(h\) be as in Lemma~\ref{lem:outer-potential}, and
suppose that none of the points \(x_0\pm h\), \(x_0\pm h/4\) is an atom
of \(\nu\). Let \(S\) be given, let \(s_n=\#(Y_n\cap I_h)\), and let
\(\mathcal Q_n\) be the function \(Q_{s}\) of \eqref{eq:discrete-field}
for \(I=I_h\) and \(Y=Y_n\). Then
\begin{equation}\label{eq:discrete-counts}
 \frac{s_n}{n}\longrightarrow a_h,
 \qquad
 \frac{\#\{y\in Y_n:(y-x_0)/h\in A\}}{s_n}
 \longrightarrow\mu_h(A),
\end{equation}
and \(\mathcal Q_n\to\widetilde U_h\) locally uniformly on \(\Omega_0\).
Moreover, \(n+r_n=N_n+d_n\) with
\begin{equation}\label{eq:discrete-degree}
 d_n=r_n+\#(X_n\cap S)=o(s_n).
\end{equation}
\end{lemma}

\begin{proof}
The limits \eqref{eq:discrete-counts} follow from the weak convergence
of \(\frac1n\sum_{y\in Y_n}\delta_y\) to \(\nu\), since the endpoints of
the intervals in question are not atoms of \(\nu\). By
\eqref{eq:field-derivative},
\[
 \mathcal Q_n'(z)
 =-\frac{h}{s_n}\sum_{y\in Y_n\setminus I_h}
   \frac1{x_0+hz-y}.
\]
For \(z\) in a compact subset of \(\Omega_0\), the functions
\(y\mapsto(x_0+hz-y)^{-1}\) on \([-1,1]\setminus I_h\) are uniformly
bounded and equicontinuous. Since \(n/s_n\to1/a_h\) and the endpoints of
\(I_h\) are not atoms of \(\nu\), weak convergence gives
\(\mathcal Q_n'\to\widetilde U_h'\) locally uniformly on \(\Omega_0\),
and integration from \(0\) gives
\(\mathcal Q_n\to\widetilde U_h\). Finally, \eqref{eq:discrete-degree}
follows from \(r_n=o(n)\) and \(s_n/n\to a_h>0\).
\end{proof}

Let \(x_0\) be as in Lemma~\ref{lem:outer-potential}; almost every
point of \(E\) with \(w>0\) has the required properties. Let
\(\epsilon_H\), \(\delta_H\), \(\Omega_H\), and \(\mathcal U_H\) be as
in Proposition~\ref{prop:weighted}. Since \(\overline{\Omega_H}\) is a
compact subset of \(\Omega_0\), Lemma~\ref{lem:outer-potential} gives
\(\sup_{\Omega_H}|\widetilde U_h-Q|\to0\) and \(\mu_h(A)\to1/4\) as
\(h\downarrow0\). Hence every sufficiently small \(h\) satisfies
\[
 \sup_{\Omega_H}|\widetilde U_h-Q|<\frac{\delta_H}2,
 \qquad
 \mu_h(A)<\frac14+\frac{\epsilon_H}{2},
\]
and for all but countably many of these \(h\) the points \(x_0\pm h\),
\(x_0\pm h/4\) are not atoms of \(\nu\). Fix such an \(h\), and let
\(S\) be given. By Lemma~\ref{lem:discrete-field}, for large \(n\) we
have \(\sup_{\Omega_H}|\mathcal Q_n-\widetilde U_h|<\delta_H/2\), so
that \(\mathcal Q_n\in\mathcal U_H\); the sets \(Y_n\) satisfy
\eqref{eq:central-count}; and \(d_n=o(s_n)\). Hence
Proposition~\ref{prop:weighted} applies to \(I_h\), the sets \(Y_n\),
and the integers \(d_n\).

\begin{proposition}\label{prop:local}
Let \((X_n)\) and \((r_n)\) be as in Theorem~\ref{thm:main}, let
\(\mathcal N\) be as in \eqref{eq:weak-limit}, and let \(H>1\). There is
\(c_H>0\), depending only on \(H\), such that for almost every
\(x\in(-1,1)\) there are arbitrarily short open intervals \(I\), with
\(x\in I\) and \(\overline I\subset(-1,1)\), having the following
property. For every finite set \(S\subset[-1,1]\) and every sufficiently
large \(n\in\mathcal N\) there are values \(v_y\in[-1,1]\),
\(y\in X_n\setminus S\), such that every \(p\in\Pi_{n+r_n}\) with
\(p(y)=v_y\) for all \(y\in X_n\setminus S\) satisfies
\[
 |\{y\in I:|p(y)|>H\}|\ge c_H|I| .
\]
\end{proposition}

\begin{proof}
Let \(c_H\) be the smallest of \(1/2\) and the constants of
Propositions~\ref{prop:weighted} and~\ref{prop:sparse}. For almost
every \(x\) with \(V(x)>m_0\) the assertion was proved in
Section~\ref{subsec:above}; see
\eqref{eq:interval-measure}. If \(m_0=-\infty\), this covers
almost every \(x\). If \(m_0>-\infty\), the remaining points form the
set \(E\). In Section~\ref{subsec:minimum} the assertion was proved,
with \(N_n+d_n=n+r_n\), for almost every \(x\in E\) with \(w(x)=0\) by
means of Proposition~\ref{prop:sparse}, and for almost every \(x\in E\)
with \(w(x)>0\) by means of Proposition~\ref{prop:weighted}, with
\(I=I_h\). In each case the intervals \(I\) do not depend on \(S\).
\end{proof}

\section{Finitely many rows}
\label{sec:finite}

\begin{proposition}\label{prop:finite}
Let \(H>1\), \(\delta>0\), and \(N_0\ge1\).
There are finitely many distinct indices \(n_1,\ldots,n_k\ge N_0\) and
a continuous function \(g\) on \([-1,1]\) with \(\norm{g}_\infty\le1\)
such that, for every choice of polynomials
\[
 p_j\in\Pi_{n_j+r_{n_j}}\quad\text{with}\quad
 p_j=g\text{ on }X_{n_j}\qquad(1\le j\le k),
\]
we have
\begin{equation}\label{eq:finite-measure}
 \Bigl|\bigcap_{j=1}^k\{x\in[-1,1]:|p_j(x)|\le H\}\Bigr|<\delta.
\end{equation}
\end{proposition}

\begin{proof}
Let \(\mathcal N\) and \(c_H\) be as in Proposition~\ref{prop:local},
and put \(c_*=c_H/2\). We construct the indices \(n_j\in\mathcal N\)
one at a time, together with values in \([-1,1]\) at the points of the
rows \(X_{n_j}\); a point that belongs to several of these rows receives
its value when it first occurs.

\emph{Step 1.} Suppose that some rows have been chosen and that values
have been assigned on their union \(S\), and let \(J\subset(-1,1)\) be
an open interval. We show that one can choose further rows, with indices
\(n'_1<\dots<n'_q\) in \(\mathcal N\) larger than \(N_0\) and than all
previous indices, and assign values in \([-1,1]\) at their points
outside \(S\), such that for every choice of
\(p_i\in\Pi_{n'_i+r_{n'_i}}\) taking the assigned values on
\(X_{n'_i}\) \((1\le i\le q)\),
\begin{equation}\label{eq:interval-union}
 \Bigl|J\cap\bigcup_{i=1}^q\{x:|p_i(x)|>H\}\Bigr|\ge c_*|J| .
\end{equation}
By Proposition~\ref{prop:local}, the intervals \(I\subset J\) with the
property stated there form a Vitali covering of almost all of \(J\).
Hence there are pairwise disjoint such intervals \(I_1,\dots,I_q\) with
\(\sum_i|I_i|\ge|J|/2\). For \(i=1,\dots,q\) in turn, let \(S_i\) be the
set of all points at which a value has been assigned so far, choose
\(n'_i\in\mathcal N\), larger than all previous indices and so large
that the property of Proposition~\ref{prop:local} holds for \(I_i\),
\(S_i\), and \(n'_i\), and assign the values given there at the points
of \(X_{n'_i}\setminus S_i\). Every \(p_i\in\Pi_{n'_i+r_{n'_i}}\) taking
the assigned values on \(X_{n'_i}\) then satisfies
\(|\{x\in I_i:|p_i(x)|>H\}|\ge c_H|I_i|\), and
\eqref{eq:interval-union} follows since the intervals \(I_i\) are
disjoint.

\emph{Step 2.} Suppose that rows with indices \(n_1,\dots,n_k\) have
been chosen and values assigned, and put \(d_j=n_j+r_{n_j}\). For
polynomials \(p_j\in\Pi_{d_j}\), let
\[
 Z=\bigcap_{j=1}^k\{x\in[-1,1]:|p_j(x)|\le H\},
\]
with \(Z=[-1,1]\) if \(k=0\). Every boundary point of \(Z\) in
\((-1,1)\) is a zero of some polynomial \(p_j^2-H^2\) that does not
vanish identically, so \(Z\) has at most \(2+2\sum_jd_j\) boundary
points. This bound depends only on the degrees. We can therefore fix a
partition of \([-1,1]\) into finitely many closed intervals of equal
length, independent of the polynomials \(p_j\), such that the intervals
of the partition that contain a boundary point of \(Z\) have total
length less than \(\delta/4\). Each of the other intervals of the
partition is contained in \(Z\) or disjoint from \(Z\).

Apply Step~1 successively to the interiors of all intervals of the
partition. Let \(Z'\subset Z\) be the set defined as \(Z\), with the
rows chosen in this process included and with all polynomials taking the
assigned values. If \(|Z|\ge\delta\), the intervals of the partition
contained in \(Z\) have total length at least
\(|Z|-\delta/4\ge3|Z|/4\), and by \eqref{eq:interval-union} the set
\(Z'\) omits a subset of measure at least \(c_*|J|\) of each such
interval \(J\). Hence
\begin{equation}\label{eq:contraction}
 |Z'|\le \Bigl(1-\frac{3c_*}4\Bigr)|Z|
 \qquad\text{whenever }|Z|\ge\delta.
\end{equation}

\emph{Step 3.} Starting with no rows, apply Step~2 successively \(q\)
times, where \(2(1-3c_*/4)^q<\delta\). By \eqref{eq:contraction}, the
rows \(n_1,\dots,n_k\) and the values obtained in this way have the
property that \(|Z|<\delta\) for every choice of polynomials
\(p_j\in\Pi_{d_j}\) taking the assigned values on \(X_{n_j}\). Let \(g\)
be the continuous function on \([-1,1]\) that takes the assigned values
at the points of \(X_{n_1}\cup\dots\cup X_{n_k}\), is linear between
consecutive points of this set, and is constant on the two remaining
intervals. Then \(\norm{g}_\infty\le1\), and \eqref{eq:finite-measure}
holds.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:baire}

Let \(C[-1,1]\) be the Banach space of real continuous functions on
\([-1,1]\) with the uniform norm. For \(H>0\) and positive integers
\(N,k\), let \(\mathcal O_{H,N,k}\) be the set of all \(f\in C[-1,1]\)
for which there is a finite set \(\mathcal M\subset\{N,N+1,\ldots\}\)
such that every choice of polynomials
\[
 p_n\in\Pi_{n+r_n}\quad\text{with}\quad
 p_n=f\text{ on }X_n\qquad(n\in\mathcal M)
\]
satisfies
\[
 \Bigl|\bigcap_{n\in\mathcal M}\{x\in[-1,1]:|p_n(x)|\le H\}\Bigr|
 <\frac1k.
\]

\begin{lemma}\label{lem:stability}
If \(H>H'>0\), then
\(\mathcal O_{H,N,k}\) is contained in the interior of
\(\mathcal O_{H',N,k}\).
\end{lemma}

\begin{proof}
Let \(f\in\mathcal O_{H,N,k}\), with \(\mathcal M\) as in the
definition. For \(n\in\mathcal M\), let \(L_n\) be the Lagrange
interpolation operator for \(X_n\), with fundamental polynomials
\(\ell_{n,\xi}\), \(\xi\in X_n\), and put
\[
 \Lambda=1+\sum_{n\in\mathcal M}\sum_{\xi\in X_n}
 \norm{\ell_{n,\xi}}_\infty.
\]
Let \(g\in C[-1,1]\) with \(\norm{g-f}_\infty<(H-H')/\Lambda\), and let
\(p_n\in\Pi_{n+r_n}\) with \(p_n=g\) on \(X_n\) for \(n\in\mathcal M\).
Then \(q_n=p_n-L_n(g-f)\) belongs to \(\Pi_{n+r_n}\) and \(q_n=f\) on
\(X_n\). Moreover \(\norm{L_n(g-f)}_\infty<H-H'\), so that
\[
 \{x\in[-1,1]:|p_n(x)|\le H'\}\subset\{x\in[-1,1]:|q_n(x)|\le H\}.
\]
Since \(f\in\mathcal O_{H,N,k}\), the intersection of the sets on the
right over \(n\in\mathcal M\) has measure less than \(1/k\). Hence
\(g\in\mathcal O_{H',N,k}\).
\end{proof}

\begin{lemma}\label{lem:dense-open}
For all positive integers \(j,N,k\), the interior of
\(\mathcal O_{j,N,k}\) is dense in \(C[-1,1]\).
\end{lemma}

\begin{proof}
Let an open ball in \(C[-1,1]\) be given. It contains a polynomial
\(h\), and there is \(\varepsilon>0\) such that \(h+\varepsilon g\)
belongs to the ball whenever \(\norm{g}_\infty\le1\).
Apply Proposition~\ref{prop:finite} with
\[
 H>\max\left\{1,\frac{j+1+\norm{h}_\infty}{\varepsilon}\right\},
 \qquad \delta=\frac1k,
\]
and with \(N_0\ge N\) so large that \(n+r_n\ge\deg h\) for
\(n\ge N_0\). Let \(n_1,\dots,n_l\) and \(g\) be the resulting indices
and function, and put \(f=h+\varepsilon g\). If
\(p_i\in\Pi_{n_i+r_{n_i}}\) and \(p_i=f\) on \(X_{n_i}\), then
\(q_i=(p_i-h)/\varepsilon\) belongs to \(\Pi_{n_i+r_{n_i}}\),
\(q_i=g\) on \(X_{n_i}\), and \(|p_i(x)|\le j+1\) implies
\(|q_i(x)|<H\) for \(x\in[-1,1]\). By \eqref{eq:finite-measure},
\(f\in\mathcal O_{j+1,N,k}\) with
\(\mathcal M=\{n_1,\dots,n_l\}\), and by Lemma~\ref{lem:stability}
\(f\) lies in the interior of \(\mathcal O_{j,N,k}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:dense-open} and the Baire category theorem, there is
a function
\[
 f\in\bigcap_{j,N,k\ge1}\mathcal O_{j,N,k}.
\]
Let \(p_n\in\Pi_{n+r_n}\) with \(p_n=f\) on \(X_n\) for all \(n\ge1\),
and put
\[
 Z_{j,N}=\bigcap_{n\ge N}\{x\in[-1,1]:|p_n(x)|\le j\}.
\]
For every \(k\), the set \(Z_{j,N}\) is contained in the intersection
over the finite set \(\mathcal M\) given by
\(f\in\mathcal O_{j,N,k}\), so that \(|Z_{j,N}|<1/k\). Hence
\(|Z_{j,N}|=0\). If \(x\in[-1,1]\) lies outside the null set
\(\bigcup_{j,N\ge1}Z_{j,N}\), then for all \(j\) and \(N\) there is
\(n\ge N\) with \(|p_n(x)|>j\), that is,
\(\limsup_{n\to\infty}|p_n(x)|=\infty\).
This proves \eqref{eq:divergence}.
\end{proof}

\section*{Formalization}

A Lean 4 formalization, built on Mathlib, of the following parts of the
proof is available at \url{https://doi.org/10.5281/zenodo.22549777}:
Lemma~\ref{lem:signs}, the computations in the proof of
Lemma~\ref{lem:equilibrium}, the deduction of
\eqref{eq:interval-measure} from \eqref{eq:fundamental-growth} in
Section~\ref{subsec:above},
Proposition~\ref{prop:finite}, and Section~\ref{sec:baire}.
Its main theorem,
\texttt{ae\_limsup\_eq\_top\_of\_cardinalGrowth\_minimal} in
\path{Erdos1152/Main.lean}, derives \eqref{eq:divergence} from Remez's
inequality, the estimate \eqref{eq:fundamental-growth} on the sets
\(D_{\tau,\eta}\), and the conclusion of Proposition~\ref{prop:local} at
the points with \(V=m_0\).

\section*{Use of generative AI}

GPT-5.6 and GPT-6 Astra were used in developing the arguments of
Sections~\ref{sec:bernstein}--\ref{sec:finite}, and OpenAI Codex (GPT-6)
in developing the argument of Section~\ref{sec:baire} and in generating
the Lean formalization.
The author checked the arguments and their use of the cited results,
completed the final manuscript, and takes full responsibility for the
content.

\end{document}